\documentclass[11pt]{article}

\usepackage{tikz}
\usepackage[font=small,labelfont=bf,width=0.8\textwidth]{caption}
\usetikzlibrary{decorations.pathreplacing}
\usepackage{parskip}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{bm}
\usepackage{graphicx}
\usepackage{mathtools}
\usepackage[hidelinks]{hyperref}
\usepackage[style=numeric,language=british,giveninits,sorting=none]{biblatex}
\AtBeginBibliography{\setlength{\emergencystretch}{3em}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\title{An Additive-Cube-Free Infinite Word over \{0,1,3\}}
\author{Yuxuan Jiang}
\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
We construct a right-infinite word over $\{0,1,3\}$ avoiding three consecutive non-empty blocks of equal length and equal sum. Combined with a recent result of Jamet, this establishes that additive cubes are avoidable over every three-element integer alphabet whose elements do not form an arithmetic progression.
\end{abstract}

\section{Introduction}
Let $A$ be a finite alphabet of integers. For an integer $k\geq2$, an \emph{additive $k$th power} is a word consisting of $k$ consecutive non-empty blocks of equal length and equal sum. For $k=2$ and $k=3$, these are called \emph{additive squares} and \emph{additive cubes}, respectively. For example, the word $003111030$ is an additive cube over $\{0,1,3\}$, since it can be split into three blocks of equal length and equal sum, namely $(003)(111)(030)$. We say that a word is \emph{additive-cube-free} if none of its factors is an additive cube.

In 2014, Cassaigne et al.\ \cite{3blocks} constructed a right-infinite additive-cube-free word over the alphabet $\{0,1,3,4\}$. In 2015, Rao \cite{rao} established the avoidability of additive cubes over several three-letter alphabets, including $\{0,1,5\}$. On a binary alphabet, two blocks of equal length have equal sum if and only if they contain the same number of occurrences of each letter. An exhaustive search of all $2^{10}$ binary words of length $10$ shows that each contains an abelian cube and hence an additive cube.

Consider the affine transformation $f(x)=\alpha x+\beta$, where $\alpha\neq0$. For any block of length $\ell$ and sum $s$, its image under $f$ has length $\ell$ and sum $\alpha s+\ell\beta$. Thus two blocks of equal length have equal sums if and only if their images have equal sums. Consequently, additive-cube avoidance is preserved under affine transformations.

Given any three-letter integer alphabet $\{x,y,z\}$ with $x<y<z$, we may therefore subtract $x$ from each letter and divide by $\gcd(y-x,z-x)$ to obtain an equivalent alphabet of the form
$$\{0,a,b\},\qquad 1\leq a<b,\qquad \gcd(a,b)=1.$$
We call this the \emph{normalised form} of the alphabet. By affine equivalence, an alphabet admits a right-infinite additive-cube-free word if and only if its normalised form does.

Rao \cite{rao} conjectured that additive cubes are avoidable over every such alphabet with $b\geq6$. More recently, Jamet and Rosenfeld \cite{jametrosenfeld} established the avoidability of additive cubes over $\{0,1,2,3\}$, $\{0,1,4\}$ and $\{0,2,5\}$. Jamet \cite{jamet} subsequently proved Rao's conjecture and strengthened it to include all $b\geq4$. Since the alphabets $\{0,a,b\}$ and $\{0,b-a,b\}$ are equivalent under the transformation $x\mapsto b-x$, this leaves only two cases outside the scope of Jamet's result, namely $\{0,1,2\}$ and $\{0,1,3\}$, up to affine equivalence.

In this paper, we address the latter case and prove the following result.
\begin{theorem}\label{thm:main}
    There exists a right-infinite additive-cube-free word over
    $\{0,1,3\}$ (and hence over $\{0,2,3\}$).
\end{theorem}
Following the approach of Jamet and Rosenfeld \cite{jametrosenfeld}, we construct a morphic image of the infinite word of Cassaigne et al.\ \cite{3blocks} and reduce the verification of additive-cube avoidance to a finite graph search.

As an immediate consequence, we obtain the following.
\begin{corollary}\label{cor:non-arithmetic}
    Additive cubes are avoidable over every three-element
    integer alphabet whose elements do not form an arithmetic
    progression.
\end{corollary}
\begin{proof}
    A three-element integer alphabet forms an arithmetic progression if and only if its normalised form is $\{0,1,2\}$. All other cases follow from Theorem~\ref{thm:main} and Jamet's result \cite{jamet}.
\end{proof}

\subsubsection*{Prerequisites and Notation}
We assume familiarity with elementary linear algebra and graph theory. For completeness, the basic definitions and terminology from combinatorics on words are provided in Appendix~\ref{app:background}.

Throughout this paper, we use bold variables for words and index letters and cuts starting from $0$.
\section{Construction}

Let $A=\{0,1,3,4\}$ and $B=\{0,1,3\}$. Consider the substitution
$\varphi:A^*\to A^*$ introduced by Cassaigne et al.\ \cite{3blocks},
given by
\begin{equation}\label{eq:phi}
    \varphi(0)=03,\qquad
    \varphi(1)=43,\qquad
    \varphi(3)=1,\qquad
    \varphi(4)=01.
\end{equation}
Since $\varphi^{m+1}(0)=\varphi^m(0)\varphi^m(3)$ and $\varphi^m(3)$ is non-empty for every $m\geq0$, each iterate is a proper prefix of the next. Hence we obtain the right-infinite fixed point
$$\bm{w}=\varphi^\infty(0) =031430110343430310110\dots.$$
We shall refer to $\bm{w}$ as the \emph{source word} throughout this paper. We now define the morphism $\tau:A^*\to B^*$ by
\begin{equation}\label{eq:tau}
\begin{aligned}
    \tau(0)&=31101003,\\
    \tau(1)&=010010030,\\
    \tau(3)&=3013313,\\
    \tau(4)&=31303303.
\end{aligned}
\end{equation}
Since every letter image under $\tau$ is non-empty, we can extend $\tau$ to right-infinite words. Let
$$\bm{\xi}=\tau(\bm{w})=311010033013313010010030\dots.$$
We shall refer to $\bm{\xi}$ as the \emph{image word} throughout this paper.

\begin{theorem}\label{thm:construction}
    The right-infinite word $\bm{\xi}$ is additive-cube-free.
\end{theorem}

The remainder of this paper is devoted to proving Theorem~\ref{thm:construction}, from which Theorem~\ref{thm:main} follows immediately.

\section{Characterising Additive Cubes Algebraically}

In this section, we derive a general characterisation of additive cubes in terms of second differences. Following the approach of Jamet and Rosenfeld \cite{jametrosenfeld}, we then apply this characterisation to the image word $\bm{\xi}$.

For a finite word $\bm{u}$, we write $|\bm{u}|$ for its length and $|\bm{u}|_a$ for the number of occurrences of the letter $a$ in $\bm{u}$. For a finite or right-infinite word $\bm{y}$, we denote by $\bm{y}[i,j)$ the factor $y_i\cdots y_{j-1}$, where $0\leq i\leq j$ and $j\leq|\bm{y}|$ if $\bm{y}$ is finite, with $\bm{y}[i,i)=\bm{\epsilon}$, the empty word.

For a finite word $\bm{u}=u_0\cdots u_{m-1}$ over an alphabet of integers, we write
$$\operatorname{sum}(\bm{u})=\sum_{i=0}^{m-1}u_i.$$
Since we are interested in both the length and sum of a word, it is convenient to combine them into a vector. Define
$$L(\bm{u})=
\begin{pmatrix}
    |\bm{u}|\\
    \operatorname{sum}(\bm{u})
\end{pmatrix}.$$
Observe that $L(\bm{u}\bm{v})=L(\bm{u})+L(\bm{v})$.

A \emph{cut} at position $q$ in a right-infinite word $\bm{y}$ is the position immediately before the letter $y_q$. If $\bm{y}$ is defined over an alphabet of integers, we write
$$\Lambda_{\bm{y}}(q)=L(\bm{y}[0,q))=
\begin{pmatrix}
    q\\
    \operatorname{sum}(\bm{y}[0,q))
\end{pmatrix}.$$

\begin{lemma}\label{lem:second-differences}
    Let $\bm{y}$ be a right-infinite word over an alphabet of integers and let $0\leq q_0<q_1<q_2<q_3$. The three consecutive blocks $\bm{y}[q_0,q_1)$, $\bm{y}[q_1,q_2)$ and $\bm{y}[q_2,q_3)$ form an additive cube if and only if
    \begin{align*}
        \Lambda_{\bm{y}}(q_0)-2\Lambda_{\bm{y}}(q_1)+\Lambda_{\bm{y}}(q_2)&=\mathbf{0},\\
        \Lambda_{\bm{y}}(q_1)-2\Lambda_{\bm{y}}(q_2)+\Lambda_{\bm{y}}(q_3)&=\mathbf{0}.
    \end{align*}
\end{lemma}
\begin{proof}
    By the additivity of $L$, for each $0\leq i\leq2$ we have
    $$L(\bm{y}[q_i,q_{i+1}))=\Lambda_{\bm{y}}(q_{i+1})-\Lambda_{\bm{y}}(q_i).$$
    Thus the three blocks have equal length and equal sum if and only if
    \begin{align*}
        \Lambda_{\bm{y}}(q_1)-\Lambda_{\bm{y}}(q_0)
        &=\Lambda_{\bm{y}}(q_2)-\Lambda_{\bm{y}}(q_1)\\
        &=\Lambda_{\bm{y}}(q_3)-\Lambda_{\bm{y}}(q_2).
    \end{align*}
    Rearranging gives the desired result.
\end{proof}

We now apply Lemma~\ref{lem:second-differences} to the image word $\bm{\xi}=\tau(\bm{w})$. For convenience, we write $\Lambda=\Lambda_{\bm{\xi}}$ throughout the remainder of this paper.

Recall that the source word $\bm{w}$ is defined over $A=\{0,1,3,4\}$. For a finite word $\bm{u}\in A^*$, we define its \emph{frequency vector} (also called its \emph{Parikh vector}) by
$$\psi(\bm{u})=
\begin{pmatrix}
    |\bm{u}|_0\\
    |\bm{u}|_1\\
    |\bm{u}|_3\\
    |\bm{u}|_4
\end{pmatrix}\in\mathbb{Z}^4.$$
Observe that $\psi(\bm{u}\bm{v})=\psi(\bm{u})+\psi(\bm{v})$. For each $p\geq0$, write
$$\sigma(p)=\psi(\bm{w}[0,p)).$$

Let $\bm{u}=u_0\cdots u_{m-1}\in A^*$. Each occurrence of a letter $a$ in $\bm{u}$ contributes a block $\tau(a)$ to $\tau(\bm{u})$. By the additivity of $L$, grouping together the contributions of identical letters gives
$$L(\tau(\bm{u}))=\sum_{i=0}^{m-1}L(\tau(u_i))=\sum_{a\in A}|\bm{u}|_aL(\tau(a)).$$

Consequently, both the length and sum of $\tau(\bm{u})$ depend only on the frequency vector of $\bm{u}$.

Defining the matrix
$$\Gamma=
\begin{pmatrix}
    L(\tau(0)) & L(\tau(1)) & L(\tau(3)) & L(\tau(4))
\end{pmatrix}
=
\begin{pmatrix}
    8&9&7&8\\
    9&5&14&16
\end{pmatrix},$$
we may express the above relationship as
\begin{equation}\label{eq:gamma}
    L(\tau(\bm{u}))=\Gamma\psi(\bm{u}).
\end{equation}

Since $\bm{\xi}=\tau(\bm{w})$, every finite prefix of $\bm{\xi}$ consists of complete $\tau$-blocks followed by a proper prefix of the next $\tau$-block. Thus, for any cut $q$ in $\bm{\xi}$, there exist unique integers $p\geq0$ and $0\leq r<|\tau(w_p)|$ such that
\begin{equation}\label{eq:decomposition}
    \bm{\xi}[0,q)=\tau(\bm{w}[0,p))\tau(w_p)[0,r),
\end{equation}
as illustrated in Figure~\ref{fig:cut-decomposition}. We call $r$ the \emph{offset} of the cut $q$ within its $\tau$-block.

If $q$ lies at a $\tau$-block boundary, we take $r=0$ in the block immediately to its right.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
    \draw (0,0) rectangle (9,1);
    \draw (5,0) -- (5,1);
    \draw[dashed] (7,0) -- (7,1);

    \node at (2.5,0.5) {$p$ complete $\tau$-blocks};
    \node at (6,0.5) {$\tau(w_p)[0,r)$};
    \node at (8,0.5) {$\cdots$};
    \node[right] at (9,0.5) {$\cdots$};

    \draw[decorate, decoration={brace, amplitude=4pt}]
        (0,1.25) -- (5,1.25)
        node[midway,above=6pt] {$\tau(\bm{w}[0,p))$};

    \draw[decorate, decoration={brace, amplitude=4pt}]
        (5,1.25) -- (9,1.25)
        node[midway,above=6pt] {$\tau(w_p)$};

    \draw[decorate, decoration={brace, amplitude=4pt}]
        (7,-0.25) -- (0,-0.25)
        node[midway,below=6pt] {$\bm{\xi}[0,q)$};

    \node[below] at (7,-0.25) {cut $q$};
\end{tikzpicture}
\caption{Decomposition of the prefix $\bm{\xi}[0,q)$ into $p$ complete $\tau$-blocks and a proper prefix of length $r$ of the next $\tau$-block.}
\label{fig:cut-decomposition}
\end{figure}

Applying $L$ to both sides of Equation~\eqref{eq:decomposition} and using Equation~\eqref{eq:gamma}, we obtain
\begin{equation}\label{eq:lambda}
\begin{aligned}
    \Lambda(q)&=L(\tau(\bm{w}[0,p)))+L(\tau(w_p)[0,r))\\
    &=\Gamma\sigma(p)+L(\tau(w_p)[0,r)).
\end{aligned}
\end{equation}

Consider four cuts $0\leq q_0<q_1<q_2<q_3$ in $\bm{\xi}$, with corresponding source positions $p_j$ and offsets $r_j$ as in Equation~\eqref{eq:decomposition}. For each $0\leq j\leq3$, write
$$c_j=w_{p_j},\qquad \bm{t}_j=\tau(c_j)[0,r_j).$$
Thus $\bm{t}_j$ is the prefix of the $\tau$-block $\tau(c_j)$ preceding the cut $q_j$, and Equation~\eqref{eq:lambda} becomes
$$\Lambda(q_j)=\Gamma\sigma(p_j)+L(\bm{t}_j).$$

Since the cuts occur in increasing order, we have
$$p_0\leq p_1\leq p_2\leq p_3.$$
These inequalities need not be strict, since two distinct cuts may lie within the same $\tau$-block.

For each $0\leq j\leq2$, let
$$\bm{d}_j=\bm{w}[p_j,p_{j+1}).$$
Thus $\bm{d}_0,\bm{d}_1,\bm{d}_2$ are three consecutive, possibly empty, blocks of the source word $\bm{w}$.

For example, the four cuts illustrated in Figure~\ref{fig:four-cuts} are given by
$$(q_0,q_1,q_2,q_3)=(2,6,11,28),$$
with corresponding source positions and offsets
\begin{align*}
    (p_0,p_1,p_2,p_3)&=(0,0,1,3),\\
    (r_0,r_1,r_2,r_3)&=(2,6,3,4).
\end{align*}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small, x=0.32cm]

    \node[left] at (-0.5,2.5) {$\bm{w}$};
    \draw (0,2) rectangle (32,3);
    \foreach \x in {8,15,24}
        \draw (\x,2) -- (\x,3);

    \node at (4,2.5) {$c_0=c_1=0$};
    \node at (11.5,2.5) {$c_2=3$};
    \node at (19.5,2.5) {$1$};
    \node at (28,2.5) {$c_3=4$};
    \node[right] at (32,2.5) {$\cdots$};

    \node[above] at (0,3) {$p_0=p_1=0$};
    \node[above] at (8,3) {$p_2=1$};
    \node[above] at (24,3) {$p_3=3$};

    \draw[decorate, decoration={brace, amplitude=4pt}]
        (0,3.7) -- (8,3.7)
        node[midway,above=6pt] {$\bm{d}_1=0$};

    \draw[decorate, decoration={brace, amplitude=4pt}]
        (8,3.7) -- (24,3.7)
        node[midway,above=6pt] {$\bm{d}_2=31$};

    \foreach \x in {4,11.5,19.5,28}
        \draw[->] (\x,1.85) -- (\x,1.15)
            node[midway,right] {$\tau$};

    \node[left] at (-0.5,0.5) {$\bm{\xi}$};
    \draw (0,0) rectangle (32,1);
    \foreach \x in {8,15,24}
        \draw (\x,0) -- (\x,1);

    \foreach \a [count=\i from 0] in
        {3,1,1,0,1,0,0,3,
         3,0,1,3,3,1,3,
         0,1,0,0,1,0,0,3,0,
         3,1,3,0,3,3,0,3}
        \node at (\i+0.5,0.5) {$\a$};

    \node[right] at (32,0.5) {$\cdots$};

    \foreach \x/\j in {2/0,6/1,11/2,28/3}
        \draw[dashed] (\x,1.15) -- (\x,-0.15)
            node[below] {$q_{\j}$};

\end{tikzpicture}
\caption{Four cuts in the image word $\bm{\xi}$ and the corresponding letters and blocks in the source word $\bm{w}$. Since $p_0=p_1$, we have $\bm{d}_0=\bm{\epsilon}$.}
\label{fig:four-cuts}
\end{figure}

By the additivity of frequency vectors,
$$\psi(\bm{d}_j)=\sigma(p_{j+1})-\sigma(p_j).$$
Hence, by Equation~\eqref{eq:lambda},
\begin{align*}
    &\Lambda(q_{j+1})-\Lambda(q_j)\\
    &\quad=\Gamma\sigma(p_{j+1})+L(\bm{t}_{j+1})-(\Gamma\sigma(p_j)+L(\bm{t}_j))\\
    &\quad=\Gamma(\sigma(p_{j+1})-\sigma(p_j))+L(\bm{t}_{j+1})-L(\bm{t}_j)\\
    &\quad=\Gamma\psi(\bm{d}_j)+L(\bm{t}_{j+1})-L(\bm{t}_j).
\end{align*}
To compare consecutive blocks, we define
\begin{equation}\label{eq:imbalances}
\begin{aligned}
    u&=\psi(\bm{d}_1)-\psi(\bm{d}_0)\\
     &=\sigma(p_0)-2\sigma(p_1)+\sigma(p_2),\\
    v&=\psi(\bm{d}_2)-\psi(\bm{d}_1)\\
     &=\sigma(p_1)-2\sigma(p_2)+\sigma(p_3).
\end{aligned}
\end{equation}

Recall that $\bm{t}_j=\tau(c_j)[0,r_j)$, so each $\bm{t}_j$ is determined by $c_j$ and $r_j$. Writing $c=(c_0,c_1,c_2,c_3)$ and $r=(r_0,r_1,r_2,r_3)$, we define the correction vectors
\begin{equation}\label{eq:corrections}
\begin{aligned}
    b(c,r)&=L(\bm{t}_0)-2L(\bm{t}_1)+L(\bm{t}_2),\\
    b'(c,r)&=L(\bm{t}_1)-2L(\bm{t}_2)+L(\bm{t}_3).
\end{aligned}
\end{equation}

\begin{proposition}\label{prop:additive-cube}
    Let $0\leq q_0<q_1<q_2<q_3$ be four cuts in $\bm{\xi}$, with $c,r,u$ and $v$ defined as above. The three consecutive blocks $\bm{\xi}[q_0,q_1)$, $\bm{\xi}[q_1,q_2)$ and $\bm{\xi}[q_2,q_3)$ form an additive cube if and only if
    \begin{equation}\label{eq:cube}
        \Gamma u+b(c,r)=\Gamma v+b'(c,r)=\mathbf{0}.
    \end{equation}
\end{proposition}
\begin{proof}
    By Equation~\eqref{eq:lambda}, we have
    \begin{align*}
        &\Lambda(q_0)-2\Lambda(q_1)+\Lambda(q_2)\\
        &\quad=\Gamma\sigma(p_0)+L(\bm{t}_0)-2(\Gamma\sigma(p_1)+L(\bm{t}_1))+\Gamma\sigma(p_2)+L(\bm{t}_2)\\
        &\quad=\Gamma(\sigma(p_0)-2\sigma(p_1)+\sigma(p_2))+L(\bm{t}_0)-2L(\bm{t}_1)+L(\bm{t}_2)\\
        &\quad=\Gamma u+b(c,r),
    \end{align*}
    where the final equality follows from Equations~\eqref{eq:imbalances} and~\eqref{eq:corrections}. Similarly,
    $$\Lambda(q_1)-2\Lambda(q_2)+\Lambda(q_3)=\Gamma v+b'(c,r).$$
    The result follows from Lemma~\ref{lem:second-differences}.
\end{proof}

Since $c_j\in A$ and $0\leq r_j<|\tau(c_j)|$, there are only finitely many possibilities for each $\bm{t}_j$. Consequently, the correction vectors $b(c,r)$ and $b'(c,r)$ can take only finitely many values. However, the vectors $u,v\in\mathbb{Z}^4$ are not \emph{a priori} bounded.

Our aim is therefore to show that it suffices to consider only finitely many possibilities for $u$ and $v$, thereby reducing the problem to a finite search. To achieve this, we exploit the fact that $\bm{w}$ is a fixed point of $\varphi$.

\section{The Ancestor Graph}

Once again, we follow the approach of Jamet and Rosenfeld \cite{jametrosenfeld}. Our aim is to show that no four cuts in $\bm{\xi}$ satisfy Equation~\eqref{eq:cube} by reducing the problem to one of reachability in a directed graph.

\subsection{Parent and Child Positions}

Recall that $\bm{w}=\varphi(\bm{w})$. Thus, every letter occurrence in $\bm{w}$ belongs to a unique $\varphi$-block. For example,
$$\bm{w}=\underbrace{03}_{\varphi(0)}\underbrace{1}_{\varphi(3)}\underbrace{43}_{\varphi(1)}\underbrace{01}_{\varphi(4)}\underbrace{1}_{\varphi(3)}\cdots.$$

For each $p\geq0$, define
$$\eta(p)=|\varphi(\bm{w}[0,p))|.$$
Thus $\eta(p)$ is the starting position of the $\varphi$-block corresponding to $w_p$. Since $\eta(p+1)$ is the starting position of the next $\varphi$-block, we have
$$\bm{w}[\eta(p),\eta(p+1))=\varphi(w_p).$$

\begin{definition}[Parent and child positions]\label{def:parent-child}
    Let $p,q$ be non-negative integers. We say that $p$ is the \emph{parent} of $q$, or equivalently that $q$ is a \emph{child} of $p$, if
    $$\eta(p)\leq q<\eta(p+1).$$
\end{definition}

\begin{example}\label{ex:parent-child}
    Consider the letter $w_4=3$. From the decomposition
    $$\bm{w}=\underbrace{03}_{\varphi(0)}\underbrace{1}_{\varphi(3)}\underbrace{43}_{\varphi(1)}\underbrace{01}_{\varphi(4)}\cdots,$$
    we see that this occurrence of $3$ belongs to the image of $w_2=1$. Thus position $2$ is the parent of position $4$.

    Indeed, we have
    \begin{align*}
        \eta(2)&=|\varphi(03)|=|031|=3,\\
        \eta(3)&=|\varphi(031)|=|03143|=5.
    \end{align*}
    Hence $\eta(2)\leq4<\eta(3)$, and the children of position $2$ are precisely positions $3$ and $4$.
\end{example}

\begin{lemma}\label{lem:unique-parent}
    Every position in $\bm{w}$ has a unique parent. Moreover, repeatedly taking parents of any position eventually leads to position $0$.
\end{lemma}
\begin{proof}
    Since every letter image under $\varphi$ is non-empty, we have
    $$\eta(p+1)-\eta(p)=|\varphi(w_p)|\geq1.$$
    Thus $\eta$ is strictly increasing and unbounded. Since $\eta(0)=0$, the intervals $[\eta(p),\eta(p+1))$ partition the non-negative integers. Hence every position has a unique parent by Definition~\ref{def:parent-child}.

    Now, since $w_0=0$ and $|\varphi(0)|=2$, for every $p\geq1$ we have
    $$\eta(p)\geq2+(p-1)=p+1.$$
    Thus if $p$ is the parent of $q$ and $p\geq1$, then
    $$q\geq\eta(p)\geq p+1>p.$$
    Hence every positive position has a strictly smaller parent, so repeatedly taking parents eventually leads to position $0$.
\end{proof}

We now consider how the frequency vector $\sigma(p)$ changes when passing from a parent to one of its children.

Recall from Equation~\eqref{eq:phi} that
$$\varphi(0)=03,\qquad \varphi(1)=43,\qquad \varphi(3)=1,\qquad \varphi(4)=01.$$
Define the \emph{substitution matrix} of $\varphi$ by
$$M=
\begin{pmatrix}
    \psi(\varphi(0)) & \psi(\varphi(1)) & \psi(\varphi(3)) & \psi(\varphi(4))
\end{pmatrix}
=
\begin{pmatrix}
    1&0&0&1\\
    0&0&1&1\\
    1&1&0&0\\
    0&1&0&0
\end{pmatrix}.$$

For any $\bm{u}\in A^*$, each occurrence of a letter $a$ in $\bm{u}$ contributes $\psi(\varphi(a))$ to the frequency vector of $\varphi(\bm{u})$. Hence
\begin{equation}\label{eq:substitution-matrix}
    \psi(\varphi(\bm{u}))=\sum_{a\in A}|\bm{u}|_a\psi(\varphi(a))=M\psi(\bm{u}).
\end{equation}

Recall that $\sigma(p)=\psi(\bm{w}[0,p))$ is the frequency vector of the prefix of $\bm{w}$ of length $p$. The following lemma relates the frequency vectors associated with a parent and its child.
\begin{lemma}\label{lem:parent-frequency}
    Let $q$ be a child of $p$ and let $\bm{a}=\varphi(w_p)[0,q-\eta(p))$. Then
    \begin{equation}\label{eq:parent-frequency}
        \sigma(q)=M\sigma(p)+\psi(\bm{a}).
    \end{equation}
\end{lemma}
\begin{proof}
    Since $q$ is a child of $p$, the prefix $\bm{w}[0,q)$ consists of the complete images of the letters preceding $w_p$, followed by the proper prefix $\bm{a}$ of $\varphi(w_p)$. This is analogous to the decomposition illustrated in Figure~\ref{fig:cut-decomposition}, with $\varphi$ in place of $\tau$. Thus
    $$\bm{w}[0,q)=\varphi(\bm{w}[0,p))\bm{a}.$$
    Taking frequency vectors and applying Equation~\eqref{eq:substitution-matrix}, we obtain
    \begin{align*}
        \sigma(q)&=\psi(\varphi(\bm{w}[0,p)))+\psi(\bm{a})\\
        &=M\psi(\bm{w}[0,p))+\psi(\bm{a})\\
        &=M\sigma(p)+\psi(\bm{a}).
    \end{align*}
\end{proof}
\begin{example}
    Recall from Example~\ref{ex:parent-child} that position $4$ is a child of position $2$. Since $\eta(2)=3$ and $\varphi(w_2)=43$, we have
    $$\bm{a}=\varphi(w_2)[0,4-3)=4.$$
    Indeed, $\bm{w}[0,4)=0314=\varphi(03)4$. By Lemma~\ref{lem:parent-frequency},
    $$\sigma(4)=M\sigma(2)+\psi(4)
    =
    \begin{pmatrix}
        1&0&0&1\\
        0&0&1&1\\
        1&1&0&0\\
        0&1&0&0
    \end{pmatrix}
    \begin{pmatrix}
        1\\0\\1\\0
    \end{pmatrix}
    +
    \begin{pmatrix}
        0\\0\\0\\1
    \end{pmatrix}
    =
    \begin{pmatrix}
        1\\1\\1\\1
    \end{pmatrix}.$$
\end{example}

\subsection{Constructing the Graph}

We now extend the parent-child relationship to quadruples of positions in $\bm{w}$.
\begin{definition}[Parent and child quadruples]\label{def:child-quadruple}
    Let $p=(p_0,p_1,p_2,p_3)$ and $p'=(p'_0,p'_1,p'_2,p'_3)$ be two non-decreasing quadruples of non-negative integers. We say that $p'$ is a \emph{child} of $p$ if $p'_j$ is a child of $p_j$ for each $0\leq j\leq3$, or equivalently that $p$ is a \emph{parent} of $p'$.
\end{definition}

Let $p'=(p'_0,p'_1,p'_2,p'_3)$ be a child of $p=(p_0,p_1,p_2,p_3)$. For each $0\leq j\leq3$, let $\bm{a}_j$ be the proper prefix of $\varphi(w_{p_j})$ preceding the chosen child $p'_j$. By Lemma~\ref{lem:parent-frequency}, we have
$$\sigma(p'_j)=M\sigma(p_j)+\psi(\bm{a}_j).$$

Let $u,v$ and $u',v'$ be the vectors associated with $p$ and $p'$, respectively, as defined in Equation~\eqref{eq:imbalances}. Substituting the above expression, we obtain
\begin{align*}
    u'&=\sigma(p'_0)-2\sigma(p'_1)+\sigma(p'_2)\\
    &=M\sigma(p_0)+\psi(\bm{a}_0)-2(M\sigma(p_1)+\psi(\bm{a}_1))+M\sigma(p_2)+\psi(\bm{a}_2)\\
    &=M(\sigma(p_0)-2\sigma(p_1)+\sigma(p_2))+\psi(\bm{a}_0)-2\psi(\bm{a}_1)+\psi(\bm{a}_2)\\
    &=Mu+\psi(\bm{a}_0)-2\psi(\bm{a}_1)+\psi(\bm{a}_2).
\end{align*}
Similarly,
$$v'=Mv+\psi(\bm{a}_1)-2\psi(\bm{a}_2)+\psi(\bm{a}_3).$$

We therefore obtain the following transition equations:
\begin{equation}\label{eq:transitions}
\begin{aligned}
    u'&=Mu+\psi(\bm{a}_0)-2\psi(\bm{a}_1)+\psi(\bm{a}_2),\\
    v'&=Mv+\psi(\bm{a}_1)-2\psi(\bm{a}_2)+\psi(\bm{a}_3).
\end{aligned}
\end{equation}

Thus, to capture every parent-child transition, it suffices to record $c,u$ and $v$, rather than the positions $p_j$ themselves.

\begin{definition}[Ancestor graph]\label{def:ancestor-graph}
    Let $G$ be the directed graph with vertex set
    $$V(G)=A^4\times\mathbb{Z}^4\times\mathbb{Z}^4.$$
    We place a directed edge from $(c,u,v)$ to $(c',u',v')$ if there exist words $\bm{a}_j,\bm{b}_j\in A^*$ such that
    $$\varphi(c_j)=\bm{a}_jc'_j\bm{b}_j\qquad(0\leq j\leq3)$$
    and $u'$ and $v'$ satisfy Equation~\eqref{eq:transitions} for these choices of $\bm{a}_j$.
\end{definition}

To each non-decreasing quadruple $p=(p_0,p_1,p_2,p_3)$ of positions in $\bm{w}$, we associate the vertex
$$V(p)=(c,u,v),$$
where $c=(w_{p_0},w_{p_1},w_{p_2},w_{p_3})$ and $u,v$ are defined as in Equation~\eqref{eq:imbalances}.

\begin{lemma}\label{lem:graph-edge}
    If $p'$ is a child of $p$, then there is a directed edge from $V(p)$ to $V(p')$ in $G$.
\end{lemma}
\begin{proof}
    Write $V(p)=(c,u,v)$ and $V(p')=(c',u',v')$. Since $p'_j$ is a child of $p_j$, the letter $c'_j=w_{p'_j}$ occurs in the $\varphi$-block $\varphi(c_j)$. Thus we may write
    $$\varphi(c_j)=\bm{a}_jc'_j\bm{b}_j,$$
    where $\bm{a}_j$ is the prefix preceding the chosen child and $\bm{b}_j$ is the remaining suffix. Furthermore, Equation~\eqref{eq:transitions} holds for these choices of $\bm{a}_j$. Hence, by Definition~\ref{def:ancestor-graph}, there is a directed edge from $V(p)$ to $V(p')$ in $G$.
\end{proof}

\begin{remark}
    Definition~\ref{def:ancestor-graph} permits the four children to be chosen independently, even when some parent positions coincide. Consequently, the graph may admit choices of children that do not preserve the ordering of positions. For our purposes, the forward implication of Lemma~\ref{lem:graph-edge} suffices.
\end{remark}

\subsection{Starting Vertices}

By Lemma~\ref{lem:unique-parent}, any non-decreasing quadruple $p$ with $p_0<p_3$ can be obtained from $(0,0,0,0)$ by successively choosing children. Consider the first quadruple $\widehat{p}=(\widehat{p}_0,\widehat{p}_1,\widehat{p}_2,\widehat{p}_3)$ in this sequence for which the four positions are no longer all equal. Since the four positions share a common parent and every letter image under $\varphi$ has length at most two, $\widehat{p}_0$ and $\widehat{p}_3$ must be the two distinct positions of a $\varphi$-block of length two.

\begin{example}
    Recall the decomposition
    $$\bm{w}=\underbrace{03}_{\varphi(0)}\underbrace{1}_{\varphi(3)}\underbrace{43}_{\varphi(1)}\underbrace{01}_{\varphi(4)}\cdots.$$
    Consider the sequence of parent-child quadruples
    $$(0,0,0,0)\longrightarrow(1,1,1,1)\longrightarrow(2,2,2,2)\longrightarrow(3,3,4,4).$$
    Here $\widehat{p}=(3,3,4,4)$, and the four positions share the common parent $2$, with $\varphi(w_2)=43$, corresponding to positions 3 and 4.
\end{example}

More generally, suppose that the common parent is position $i$, with $\varphi(w_i)=xy$. Writing $k=\eta(i)$, the two children of position $i$ are positions $k$ and $k+1$, with $w_k=x$ and $w_{k+1}=y$.

This gives exactly three possibilities for $\widehat{p}$:
\begin{align*}
    &(k,k,k,k+1),\\
    &(k,k,k+1,k+1),\\
    &(k,k+1,k+1,k+1).
\end{align*}

We now determine the vertices corresponding to these three quadruples. Observe that since $w_k=x$, we have
$$\sigma(k+1)=\sigma(k)+\psi(x).$$

For example, consider $\widehat{p}=(k,k,k,k+1)$. Then $c=(w_k,w_k,w_k,w_{k+1})=(x,x,x,y)$. By Equation~\eqref{eq:imbalances}, we have
\begin{align*}
    u&=\sigma(k)-2\sigma(k)+\sigma(k)=\mathbf{0},\\
    v&=\sigma(k)-2\sigma(k)+\sigma(k+1)=\psi(x).
\end{align*}
Proceeding similarly for the remaining two cases, we obtain
$$
\begin{array}{c|c|c|c}
    \widehat{p} & c & u & v\\
    \hline
    (k,k,k,k+1) & (x,x,x,y) & \mathbf{0} & \psi(x)\\
    (k,k,k+1,k+1) & (x,x,y,y) & \psi(x) & -\psi(x)\\
    (k,k+1,k+1,k+1) & (x,y,y,y) & -\psi(x) & \mathbf{0}
\end{array}
$$

Observe that for each of the three cases, the resulting vertex depends only on the letters $x$ and $y$, irrespective of the position $k$. By Equation~\eqref{eq:phi}, the only possible length-two images under $\varphi$ are $03$, $43$ and $01$. Thus there are precisely nine possible vertices at the first separation.

\begin{definition}[Starting vertices]\label{def:starting-vertices}
    We define the set of \emph{starting vertices} of the ancestor graph $G$ by
    $$S=\bigcup_{xy\in\{03,43,01\}}
    \left\{
    \begin{array}{@{}r@{\;}r@{\;}r@{}}
        ((x,x,x,y), & \mathbf{0}, & \psi(x)),\\[3pt]
        ((x,x,y,y), & \psi(x), & -\psi(x)),\\[3pt]
        ((x,y,y,y), & -\psi(x), & \mathbf{0})\phantom{,}
    \end{array}
    \right\}.$$
\end{definition}

\begin{lemma}\label{lem:reachability}
    Let $p=(p_0,p_1,p_2,p_3)$ be a non-decreasing quadruple of positions in $\bm{w}$ with $p_0<p_3$. Then $V(p)$ is reachable from some vertex in $S$.
\end{lemma}
\begin{proof}
    By Lemma~\ref{lem:unique-parent}, there exists a finite sequence of quadruples
    $$p^{(0)}=(0,0,0,0),\quad p^{(1)},\quad\ldots,\quad p^{(m)}=p,$$
    where $p^{(i+1)}$ is a child of $p^{(i)}$ for each $0\leq i<m$. Since taking parents preserves the ordering of positions, each quadruple in this sequence is non-decreasing.

    Let $t$ be the smallest index for which the entries of $p^{(t)}$ are not all equal. Such an index exists since $p_0<p_3$. Then $p^{(t)}=\widehat{p}$ and, by the preceding discussion, $V(\widehat{p})\in S$.
    
    By Lemma~\ref{lem:graph-edge}, there is a directed edge from $V(p^{(i)})$ to $V(p^{(i+1)})$ for each $t\leq i<m$. Hence there is a directed walk from $V(p^{(t)})$ to $V(p)$, as required.
\end{proof}

Suppose that $\bm{\xi}$ contains an additive cube determined by four cuts $q_0<q_1<q_2<q_3$, and let $p$ be the corresponding quadruple of source positions, as defined in Section~3.

If the four cuts belong to more than one $\tau$-block, then $p_0<p_3$. By Lemma~\ref{lem:reachability}, the corresponding vertex $V(p)$ is reachable from $S$ and, by Proposition~\ref{prop:additive-cube}, satisfies Equation~\eqref{eq:cube} for the corresponding offsets $r$.

It remains to consider the case $p_0=p_3$, in which all four cuts lie within a single $\tau$-block. The following lemma rules out this possibility.

\begin{lemma}\label{lem:internal-cubes}
    For every $a\in A$, the word $\tau(a)$ is additive-cube-free.
\end{lemma}
\begin{proof}
    Since $|\tau(a)|\leq9$ for every $a\in A$, any additive cube occurring in $\tau(a)$ must consist of three blocks of length at most $3$. Checking all $37$ candidate occurrences across the four words in Equation~\eqref{eq:tau} gives the result.
\end{proof}

\begin{proposition}\label{prop:graph-reachability}
    If $\bm{\xi}$ contains an additive cube, then there exists a vertex $(c,u,v)$ reachable from $S$ in $G$ and a quadruple of offsets $r=(r_0,r_1,r_2,r_3)$ with $0\leq r_j<|\tau(c_j)|$ for each $0\leq j\leq3$ such that
    $$\Gamma u+b(c,r)=\Gamma v+b'(c,r)=\mathbf{0}.$$
\end{proposition}
\begin{proof}
    Suppose that $\bm{\xi}$ contains an additive cube determined by four cuts $0\leq q_0<q_1<q_2<q_3$. By Equation~\eqref{eq:decomposition}, each cut $q_j$ determines a unique source position $p_j$ and offset $r_j$ satisfying $0\leq r_j<|\tau(w_{p_j})|$.

    Since the cuts occur in increasing order, we have $p_0\leq p_1\leq p_2\leq p_3$. By Lemma~\ref{lem:internal-cubes}, the four cuts cannot all lie within the same $\tau$-block, so $p_0<p_3$. Hence, by Lemma~\ref{lem:reachability}, the vertex $V(p)=(c,u,v)$ associated with $p=(p_0,p_1,p_2,p_3)$ is reachable from $S$.

    Finally, since the four cuts determine an additive cube, Proposition~\ref{prop:additive-cube} gives
    $$\Gamma u+b(c,r)=\Gamma v+b'(c,r)=\mathbf{0},$$
    where $c_j=w_{p_j}$ and $r=(r_0,r_1,r_2,r_3)$, as required.
\end{proof}

By Proposition~\ref{prop:graph-reachability}, to prove Theorem~\ref{thm:construction}, it suffices to show that no vertex reachable from $S$ satisfies Equation~\eqref{eq:cube} for any valid choice of offsets $r$.

However, the graph $G$ is infinite, since the vectors $u$ and $v$ take values in $\mathbb{Z}^4$. In the next section, we establish bounds on these vectors along any directed walk from $S$ to a vertex satisfying Equation~\eqref{eq:cube}, thereby reducing the problem to a finite graph search.

\section{Bounding the Graph}

Following the spectral approach of Cassaigne et al.\ \cite{3blocks} and Jamet and Rosenfeld \cite{jametrosenfeld}, we exploit the expanding and contracting directions of $M$ to establish bounds on the vectors $u$, $v$ and $u+v$ along any directed walk from a starting vertex to a vertex satisfying Equation~\eqref{eq:cube} for some valid choice of offsets $r$. All numerical inequalities involving algebraic numbers are verified using interval arithmetic with rational endpoints and outward rounding. The implementation is provided in the supplementary material.

\subsection{The Transition Equations}

Consider a directed walk in $G$ of length $n$,
$$(c^{(0)},u^{(0)},v^{(0)})\longrightarrow\cdots\longrightarrow(c^{(n)},u^{(n)},v^{(n)}),$$
where $(c^{(0)},u^{(0)},v^{(0)})\in S$ and $(c^{(n)},u^{(n)},v^{(n)})$ satisfies Equation~\eqref{eq:cube} for some valid choice of offsets $r$.

Recall from Equation~\eqref{eq:transitions} that
\begin{align*}
    u^{(i+1)}&=Mu^{(i)}+\psi(\bm{a}_0)-2\psi(\bm{a}_1)+\psi(\bm{a}_2),\\
    v^{(i+1)}&=Mv^{(i)}+\psi(\bm{a}_1)-2\psi(\bm{a}_2)+\psi(\bm{a}_3),
\end{align*}
where $\bm{a}_j$ is defined as in Definition~\ref{def:ancestor-graph} for the transition from vertex $i$ to vertex $i+1$. Since $\varphi(0)=03$, $\varphi(1)=43$, $\varphi(3)=1$ and $\varphi(4)=01$, we have
$$\bm{a}_j\in\{\bm{\epsilon},0,4\}.$$

Observe that adding the two transition equations gives
\begin{align*}
    u^{(i+1)}+v^{(i+1)}
    &=M(u^{(i)}+v^{(i)})\\
    &\quad+\psi(\bm{a}_0)-\psi(\bm{a}_1)-\psi(\bm{a}_2)+\psi(\bm{a}_3).
\end{align*}

Since all three sequences satisfy a recurrence of the same form, we shall treat them simultaneously. Let $(z_i)_{i=0}^n$ denote any one of the sequences
$$(u^{(i)})_{i=0}^n,\qquad (v^{(i)})_{i=0}^n,\qquad (u^{(i)}+v^{(i)})_{i=0}^n.$$
In each case, we obtain a recurrence of the form
\begin{equation}\label{eq:recurrence}
    z_{i+1}=Mz_i+e_i,
\end{equation}
where $e_i$ denotes the correction term arising from the transition from vertex $i$ to vertex $i+1$.

For example, if $z_i=u^{(i)}$, then
$$e_i=\psi(\bm{a}_0)-2\psi(\bm{a}_1)+\psi(\bm{a}_2).$$
The coefficients of $\psi(\bm{a}_0),\ldots,\psi(\bm{a}_3)$ are therefore $1,-2,1,0$, respectively.

More generally, we may write
\begin{equation}\label{eq:error-term}
    e_i=\sum_{j=0}^3\alpha_j\psi(\bm{a}_j),
\end{equation}
where the coefficient vector $\alpha=(\alpha_0,\alpha_1,\alpha_2,\alpha_3)$ depends on the choice of sequence $(z_i)_{i=0}^n$ as follows:
$$
\begin{array}{c|c}
    z_i & \alpha\\
    \hline
    u^{(i)} & (1,-2,1,0)\\
    v^{(i)} & (0,1,-2,1)\\
    u^{(i)}+v^{(i)} & (1,-1,-1,1)
\end{array}
$$

Observe that in each case, the positive coefficients sum to $2$ and the negative coefficients sum to $-2$. Thus $e_i$ can always be expressed as the sum of two differences of frequency vectors of proper prefixes of letter images under $\varphi$.

For a finite non-empty set $P\subseteq\mathbb{R}^d$, define its \emph{diameter} by
$$\operatorname{diam}(P)=\max_{x,y\in P}\|x-y\|,$$
where $\|\cdot\|$ denotes the Euclidean norm.

\begin{lemma}\label{lem:correction-bound}
    Let $P\subseteq\mathbb{R}^d$ be a finite non-empty set and let $x_0,x_1,x_2,x_3\in P$. For any
    $$\alpha\in\{(1,-2,1,0),(0,1,-2,1),(1,-1,-1,1)\},$$
    we have
    $$\left\|\sum_{j=0}^3\alpha_jx_j\right\|\leq2\operatorname{diam}(P).$$
\end{lemma}
\begin{proof}
    In each case, the positive coefficients sum to $2$ and the negative coefficients sum to $-2$. Thus the linear combination can be written as the sum of two differences of elements of $P$. For example, when $\alpha=(1,-2,1,0)$, we have
    $$x_0-2x_1+x_2=(x_0-x_1)+(x_2-x_1).$$
    Since each difference has norm at most $\operatorname{diam}(P)$, the result follows from the triangle inequality.
\end{proof}

Let $F:\mathbb{R}^4\to\mathbb{R}^d$ be a linear map. By Equation~\eqref{eq:error-term} and linearity, we have
$$Fe_i=\sum_{j=0}^3\alpha_jF\psi(\bm{a}_j).$$
Since $\bm{a}_j\in\{\bm{\epsilon},0,4\}$, applying Lemma~\ref{lem:correction-bound} gives
\begin{equation}\label{eq:linear-correction-bound}
    \|Fe_i\|\leq2\operatorname{diam}\{\mathbf{0},F\psi(0),F\psi(4)\}.
\end{equation}
Note $$\psi(0)=\begin{pmatrix}1\\0\\0\\0\end{pmatrix},\qquad \psi(4)=\begin{pmatrix}0\\0\\0\\1\end{pmatrix},$$
so $F\psi(0)$ and $F\psi(4)$ are the first and fourth columns of $F$ respectively.

\subsection{A Change of Coordinates}

Although the correction terms $e_i$ are bounded, this alone does not imply that the vectors $z_i$ are bounded, since repeated multiplication by $M$ may cause certain components of $z_i$ to grow.

To understand this behaviour, we consider the eigenvalues of the substitution matrix
$$M=
\begin{pmatrix}
    1&0&0&1\\
    0&0&1&1\\
    1&1&0&0\\
    0&1&0&0
\end{pmatrix}.$$
Its characteristic polynomial is
$$\det(\lambda I-M)=\lambda^4-\lambda^3-2\lambda^2+2\lambda-1.$$

Using interval arithmetic, we verify that $M$ has four distinct eigenvalues, given approximately by
\begin{align*}
    \lambda_1&\approx-1.5051,\\
    \lambda_2&\approx1.6903,\\
    \lambda_3,\lambda_4&\approx0.4074\pm0.4766i.
\end{align*}
In particular,
$$|\lambda_1|,|\lambda_2|>1,\qquad |\lambda_3|=|\lambda_4|<1.$$

For any eigenvalue $\lambda$ of $M$, a corresponding left eigenvector is given by
$$f(\lambda)=\left(1,\lambda(\lambda-1),\lambda-1,\lambda-1+\frac{1}{\lambda}\right),$$
as can be verified by direct multiplication.

For $j\in\{1,2,3\}$, define the corresponding unit left eigenvectors by
$$\theta_j=\frac{f(\lambda_j)}{\|f(\lambda_j)\|}.$$

Since $M$ is real and $\lambda_4=\overline{\lambda_3}$, we may take $\theta_4=\overline{\theta_3}$. Hence, for any $z\in\mathbb{R}^4$, we have $|\theta_4z|=|\theta_3z|$, so any bound we establish on $|\theta_3z|$ also holds for $|\theta_4z|$. It therefore suffices to consider the first three eigenvectors, taking $\lambda_3$ to be the eigenvalue with positive imaginary part.

Since $\theta_jM=\lambda_j\theta_j$, multiplying Equation~\eqref{eq:recurrence} by $\theta_j$ gives
\begin{align*}
    \theta_jz_{i+1}&=\theta_jMz_i+\theta_je_i\\
    &=\lambda_j\theta_jz_i+\theta_je_i.
\end{align*}
Thus, writing $y_{i,j}=\theta_jz_i$, we obtain
\begin{equation}\label{eq:eigen-recurrence}
    y_{i+1,j}=\lambda_jy_{i,j}+\theta_je_i.
\end{equation}

Equation~\eqref{eq:eigen-recurrence} allows us to consider each eigencoordinate independently. Since $|\lambda_3|<1$, we shall bound $|y_{i,3}|$ by working forwards from the starting vertex. Conversely, since $|\lambda_1|,|\lambda_2|>1$, we shall bound $|y_{i,1}|$ and $|y_{i,2}|$ by working backwards from the final vertex, using Equation~\eqref{eq:cube}.

\subsection{Bounding the Eigencoordinates}

\subsubsection*{Bounding \texorpdfstring{$|y_{i,3}|$}{|y(i,3)|}}

We first establish a bound on $|y_{i,3}|$. By Equation~\eqref{eq:eigen-recurrence} and the triangle inequality, we have
$$|y_{i+1,3}|\leq|\lambda_3||y_{i,3}|+|\theta_3e_i|.$$

Consider the linear map $F_3:\mathbb{R}^4\to\mathbb{R}^2$ given by
$$F_3(x)=(\operatorname{Re}(\theta_3x),\operatorname{Im}(\theta_3x)).$$
Since $\|F_3(x)\|=|\theta_3x|$, applying Equation~\eqref{eq:linear-correction-bound} with $F=F_3$ gives
$$|\theta_3e_i|=\|F_3(e_i)\|\leq2\operatorname{diam}\{\mathbf{0},F_3(\psi(0)),F_3(\psi(4))\}.$$

Writing
$$D_3=2\operatorname{diam}\{\mathbf{0},F_3(\psi(0)),F_3(\psi(4))\},$$
we therefore have
$$|y_{i+1,3}|\leq|\lambda_3||y_{i,3}|+D_3.$$
Iterating this inequality gives
\begin{align*}
    |y_{i,3}|&\leq|\lambda_3|^i|y_{0,3}|+D_3\sum_{k=0}^{i-1}|\lambda_3|^k\\
    &=|\lambda_3|^i|y_{0,3}|+D_3\frac{1-|\lambda_3|^i}{1-|\lambda_3|}\\
    &=|\lambda_3|^i|y_{0,3}|+(1-|\lambda_3|^i)\frac{D_3}{1-|\lambda_3|}\\
    &\leq\max\left\{|y_{0,3}|,\frac{D_3}{1-|\lambda_3|}\right\},
\end{align*}
where the final inequality follows since the preceding expression is a convex combination of these two quantities.

Recall from Definition~\ref{def:starting-vertices} that for some $x\in\{0,4\}$, the pair $(u^{(0)},v^{(0)})$ is one of
$$(\mathbf{0},\psi(x)),\qquad (\psi(x),-\psi(x)),\qquad (-\psi(x),\mathbf{0}).$$
Consequently, $u^{(0)}+v^{(0)}$ is equal to $\psi(x)$, $\mathbf{0}$ or $-\psi(x)$, respectively. Thus, regardless of our choice of sequence $(z_i)_{i=0}^n$, we have
$$z_0\in\{\mathbf{0},\pm\psi(0),\pm\psi(4)\}.$$
Since both $\psi(0)$ and $\psi(4)$ are unit vectors, we have $\|z_0\|\leq1$. Hence, by the Cauchy--Schwarz inequality,
$$|y_{0,3}|=|\theta_3z_0|\leq\|\theta_3\|\|z_0\|\leq1.$$
A direct computation gives
$$\frac{D_3}{1-|\lambda_3|}<3.362.$$
Consequently,
\begin{equation}\label{eq:contracting-bound}
    |y_{i,3}|<3.362\qquad(0\leq i\leq n).
\end{equation}

\subsubsection*{Bounding \texorpdfstring{$|y_{i,1}|$ and $|y_{i,2}|$}{|y(i,1)| and |y(i,2)|}}

Recall that the final vertex of our directed walk satisfies Equation~\eqref{eq:cube}. Hence
\begin{align*}
    \Gamma u^{(n)}&=-b(c^{(n)},r),\\
    \Gamma v^{(n)}&=-b'(c^{(n)},r).
\end{align*}
Adding these two equations gives
$$\Gamma(u^{(n)}+v^{(n)})=-\big(b(c^{(n)},r)+b'(c^{(n)},r)\big).$$

Recall from Equation~\eqref{eq:corrections} that
\begin{align*}
    b(c^{(n)},r)&=L(\bm{t}_0)-2L(\bm{t}_1)+L(\bm{t}_2),\\
    b'(c^{(n)},r)&=L(\bm{t}_1)-2L(\bm{t}_2)+L(\bm{t}_3),
\end{align*}
where $\bm{t}_j=\tau(c_j^{(n)})[0,r_j)$. Consequently,
$$b(c^{(n)},r)+b'(c^{(n)},r)=L(\bm{t}_0)-L(\bm{t}_1)-L(\bm{t}_2)+L(\bm{t}_3).$$

Observe that the coefficient vectors appearing in these three expressions are precisely those introduced in Section~5.1. Thus, for each choice of sequence $(z_i)_{i=0}^n$ and its corresponding coefficient vector $\alpha$, we have
\begin{equation}\label{eq:terminal-gamma}
    \Gamma z_n=-\sum_{j=0}^3\alpha_jL(\bm{t}_j).
\end{equation}

Equation~\eqref{eq:terminal-gamma} restricts the possible values of $\Gamma z_n$, while Equation~\eqref{eq:contracting-bound} provides a bound on $|\theta_3z_n|$. To exploit these two constraints simultaneously, we define the real matrix
$$F=
\begin{pmatrix}
    \Gamma\\
    \operatorname{Re}(\theta_3)\\
    \operatorname{Im}(\theta_3)
\end{pmatrix}\in\mathbb{R}^{4\times4}.$$
Then
$$Fz_n=
\begin{pmatrix}
    \Gamma z_n\\
    \operatorname{Re}(y_{n,3})\\
    \operatorname{Im}(y_{n,3})
\end{pmatrix}.$$

A direct computation gives
$$-62.884<\det(F)<-62.883.$$
Thus $F$ is invertible and
$$z_n=F^{-1}
\begin{pmatrix}
    \Gamma z_n\\
    \operatorname{Re}(y_{n,3})\\
    \operatorname{Im}(y_{n,3})
\end{pmatrix}.$$

We first establish a bound on $|y_{n,1}|$. Write
$$\theta_1F^{-1}=(h_1,h_2,h_3,h_4).$$
Substituting the above expression for $z_n$, we obtain
\begin{align*}
    y_{n,1}&=\theta_1z_n\\
    &=\theta_1F^{-1}
    \begin{pmatrix}
        \Gamma z_n\\
        \operatorname{Re}(y_{n,3})\\
        \operatorname{Im}(y_{n,3})
    \end{pmatrix}\\
    &=(h_1,h_2)\Gamma z_n+h_3\operatorname{Re}(y_{n,3})+h_4\operatorname{Im}(y_{n,3}).
\end{align*}

Writing $H=(h_1,h_2)$ and applying the triangle inequality, we have
$$|y_{n,1}|\leq|H\Gamma z_n|+|h_3\operatorname{Re}(y_{n,3})+h_4\operatorname{Im}(y_{n,3})|.$$
We now bound these two terms separately.

For the first term, by Equation~\eqref{eq:terminal-gamma} and linearity, we have
$$H\Gamma z_n=-\sum_{k=0}^3\alpha_kHL(\bm{t}_k).$$
Since each $\bm{t}_k$ is a proper prefix of the image of some letter under $\tau$, the quantity $HL(\bm{t}_k)$ belongs to the finite set
$$P=\{HL(\bm{t}):\bm{t}\text{ is a proper prefix of }\tau(a)\text{ for some }a\in A\}\subseteq\mathbb{R}.$$
Hence, applying Lemma~\ref{lem:correction-bound}, we obtain
\begin{equation}\label{eq:terminal-diameter}
    |H\Gamma z_n|=\left|\sum_{k=0}^3\alpha_kHL(\bm{t}_k)\right|\leq2\operatorname{diam}(P).
\end{equation}

For the second term, applying the Cauchy--Schwarz inequality gives
\begin{align*}
    &|h_3\operatorname{Re}(y_{n,3})+h_4\operatorname{Im}(y_{n,3})|\\
    &\qquad\leq\sqrt{h_3^2+h_4^2}\sqrt{\operatorname{Re}(y_{n,3})^2+\operatorname{Im}(y_{n,3})^2}\\
    &\qquad=\sqrt{h_3^2+h_4^2}\,|y_{n,3}|\\
    &\qquad\leq3.362\sqrt{h_3^2+h_4^2},
\end{align*}
where the final inequality follows from Equation~\eqref{eq:contracting-bound}.

Combining these two bounds, we obtain
\begin{equation}\label{eq:terminal-bound}
    |y_{n,1}|\leq2\operatorname{diam}(P)+3.362\sqrt{h_3^2+h_4^2}.
\end{equation}
Since $P\subseteq\mathbb{R}$, we have $\operatorname{diam}(P)=\max P-\min P$. Evaluating the right-hand side of Equation~\eqref{eq:terminal-bound} gives
$$|y_{n,1}|<2.757.$$

Repeating the above argument with $\theta_2$ in place of $\theta_1$, we obtain
$$|y_{n,2}|<1.932.$$

Having established bounds on both expanding eigencoordinates at the final vertex, we now work backwards along the directed walk to obtain bounds at every preceding vertex.

For $j\in\{1,2\}$, rearranging Equation~\eqref{eq:eigen-recurrence} gives
$$y_{i,j}=\frac{y_{i+1,j}-\theta_je_i}{\lambda_j}.$$
Hence, by the triangle inequality,
$$|y_{i,j}|\leq\frac{|y_{i+1,j}|+|\theta_je_i|}{|\lambda_j|}.$$

For each $j\in\{1,2\}$, consider the linear map $F_j:\mathbb{R}^4\to\mathbb{R}$ given by
$$F_j(x)=\theta_jx.$$
Applying Equation~\eqref{eq:linear-correction-bound} with $F=F_j$, we obtain
$$|\theta_je_i|\leq2\operatorname{diam}\{0,\theta_j\psi(0),\theta_j\psi(4)\}.$$
Writing
$$D_j=2\operatorname{diam}\{0,\theta_j\psi(0),\theta_j\psi(4)\},$$
we therefore have
\begin{equation}\label{eq:backward-recurrence}
    |y_{i,j}|\leq\frac{|y_{i+1,j}|+D_j}{|\lambda_j|}.
\end{equation}

Iterating Equation~\eqref{eq:backward-recurrence} backwards from the final vertex gives
\begin{align*}
    |y_{i,j}|&\leq\frac{|y_{n,j}|}{|\lambda_j|^{n-i}}+D_j\sum_{k=1}^{n-i}\frac{1}{|\lambda_j|^k}\\
    &=\frac{|y_{n,j}|}{|\lambda_j|^{n-i}}+\frac{D_j}{|\lambda_j|-1}\left(1-\frac{1}{|\lambda_j|^{n-i}}\right)\\
    &\leq\max\left\{|y_{n,j}|,\frac{D_j}{|\lambda_j|-1}\right\},
\end{align*}
where the final inequality follows since $|\lambda_j|>1$ and hence the preceding expression is a convex combination of these two quantities.

A direct computation gives
$$\frac{D_1}{|\lambda_1|-1}<2.941,\qquad \frac{D_2}{|\lambda_2|-1}<1.755.$$
Combining these with the bounds established at the final vertex, we conclude that
\begin{equation}\label{eq:expanding-bounds}
    |y_{i,1}|<2.941,\qquad |y_{i,2}|<1.932\qquad(0\leq i\leq n).
\end{equation}

\subsection{Reduction to a Finite Graph}

Following the finite-graph reduction of Cassaigne et al.~\cite{3blocks} and its extension to morphic images by Jamet and Rosenfeld~\cite{jametrosenfeld}, we define
\begin{equation}\label{eq:admissible-vectors}
    U=\{z\in\mathbb{Z}^4:|\theta_1z|<2.941,\ |\theta_2z|<1.932,\ |\theta_3z|<3.362\}.
\end{equation}

By Equations~\eqref{eq:contracting-bound} and~\eqref{eq:expanding-bounds}, we have
$$u^{(i)},v^{(i)},u^{(i)}+v^{(i)}\in U\qquad(0\leq i\leq n).$$

To show that $U$ is finite and enumerate its elements, we first establish explicit bounds on their coordinates. Consider the real matrix
$$Q=\begin{pmatrix}
    \theta_1\\
    \theta_2\\
    \operatorname{Re}(\theta_3)\\
    \operatorname{Im}(\theta_3)
\end{pmatrix}\in\mathbb{R}^{4\times4}.$$

Since the four eigenvalues of $M$ are distinct, the corresponding left eigenvectors $\theta_1,\theta_2,\theta_3,\theta_4$ are linearly independent. Furthermore, since $\theta_4=\overline{\theta_3}$, we have
$$\operatorname{Re}(\theta_3)=\frac{\theta_3+\theta_4}{2},\qquad \operatorname{Im}(\theta_3)=\frac{\theta_3-\theta_4}{2i}.$$
Thus the rows of $Q$ are linearly independent, and hence $Q$ is invertible.

Let $z=(x_1,x_2,x_3,x_4)^\top\in U$. Then
$$z=Q^{-1}
\begin{pmatrix}
    \theta_1z\\
    \theta_2z\\
    \operatorname{Re}(\theta_3z)\\
    \operatorname{Im}(\theta_3z)
\end{pmatrix}.$$

Writing $Q^{-1}=(q_{jk})_{1\leq j,k\leq4}$, we obtain
\begin{align*}
    x_j&=q_{j1}\theta_1z+q_{j2}\theta_2z\\
    &\quad+q_{j3}\operatorname{Re}(\theta_3z)+q_{j4}\operatorname{Im}(\theta_3z).
\end{align*}
Since $|\operatorname{Re}(\theta_3z)|,|\operatorname{Im}(\theta_3z)|\leq|\theta_3z|$, applying the triangle inequality gives
$$|x_j|\leq2.941|q_{j1}|+1.932|q_{j2}|+3.362(|q_{j3}|+|q_{j4}|).$$

Computationally evaluating the right-hand side for each $j\in\{1,2,3,4\}$ gives
$$|x_1|<9.279,\qquad |x_2|<6.791,\qquad |x_3|<8.650,\qquad |x_4|<6.624.$$
Since $z\in\mathbb{Z}^4$, it follows that
\begin{equation}\label{eq:coordinate-bounds}
    |x_1|\leq9,\qquad |x_2|\leq6,\qquad |x_3|\leq8,\qquad |x_4|\leq6.
\end{equation}

There are precisely $19\cdot13\cdot17\cdot13=54\,587$ integer vectors satisfying Equation~\eqref{eq:coordinate-bounds}. For each such vector $z$, we compute $|\theta_1z|$, $|\theta_2z|$ and $|\theta_3z|$, retaining precisely those satisfying the inequalities in Equation~\eqref{eq:admissible-vectors}. This gives
$$|U|=2211.$$

\begin{definition}[Restricted ancestor graph]\label{def:restricted-graph}
    Let $G'$ be the finite subgraph of $G$ induced by the vertex set
    $$V(G')=\{(c,u,v)\in V(G):u,v,u+v\in U\}.$$
\end{definition}

We observe that $S\subseteq V(G')$. Indeed, let $(c,u,v)\in S$. As established in Section~5.3, for every $z\in\{u,v,u+v\}$, we have $\|z\|\leq1$. Since each $\theta_j$ is a unit vector, the Cauchy--Schwarz inequality gives
$$|\theta_jz|\leq\|\theta_j\|\|z\|\leq1\qquad(j\in\{1,2,3\}).$$
Thus $z$ satisfies all three inequalities in Equation~\eqref{eq:admissible-vectors}, so $u,v,u+v\in U$. Hence $(c,u,v)\in V(G')$, as required.

\begin{proposition}\label{prop:finite-reduction}
    If $\bm{\xi}$ contains an additive cube, then some vertex reachable from $S$ in $G'$ satisfies Equation~\eqref{eq:cube} for some valid choice of offsets $r$.
\end{proposition}
\begin{proof}
    By Proposition~\ref{prop:graph-reachability}, if $\bm{\xi}$ contains an additive cube, then there exists a directed walk in $G$ from $S$ to a vertex satisfying Equation~\eqref{eq:cube} for some valid choice of offsets $r$.

    By the bounds established in the preceding subsection, every vertex $(c,u,v)$ along this walk satisfies $u,v,u+v\in U$. Since $G'$ is an induced subgraph of $G$, the entire walk lies in $G'$.
\end{proof}

It therefore suffices to determine whether any vertex reachable from $S$ in $G'$ satisfies Equation~\eqref{eq:cube} for some valid choice of offsets $r$. We resolve this by an exhaustive computer search in the following section.

\section{Computational Verification}

Following Jamet and Rosenfeld~\cite[Section~6]{jametrosenfeld}, we perform a breadth-first search of $G'$ starting from the nine vertices in $S$. The outgoing edges of each visited vertex are generated using Equation~\eqref{eq:transitions}, retaining only those whose endpoints belong to $V(G')$.

Let $R$ denote the set of vertices reachable from $S$ in $G'$. Our computation gives
$$|R|=96\,303.$$

To implement the accepting condition of Jamet and Rosenfeld~\cite[Definition~19]{jametrosenfeld}, we precompute the following set for each $c\in A^4$.
$$T(c)=\{(b(c,r),b'(c,r)):0\leq r_j<|\tau(c_j)|,\ r_j\in\mathbb{Z},\ 0\leq j\leq3\}.$$
Thus $T(c)$ is the set of all possible pairs of correction vectors arising from valid choices of offsets $r$ for the fixed letter quadruple $c$.

Observe that a vertex $(c,u,v)$ satisfies Equation~\eqref{eq:cube} for some valid choice of offsets $r$ if and only if
$$(-\Gamma u,-\Gamma v)\in T(c).$$
Enumerating $T(c)$ for each of the $4^4=256$ possible $c\in A^4$ and checking every vertex in $R$, we obtain
$$\{(c,u,v)\in R:(-\Gamma u,-\Gamma v)\in T(c)\}=\varnothing.$$

\begin{proof}[Proof of Theorem~\ref{thm:construction}]
    By Proposition~\ref{prop:finite-reduction}, the existence of an additive cube in $\bm{\xi}$ would imply the existence of a vertex in $R$ satisfying Equation~\eqref{eq:cube} for some valid choice of offsets $r$. Our computational verification rules out this possibility. Hence $\bm{\xi}$ is additive-cube-free.
\end{proof}

\paragraph{Code availability.}
The Python code used to verify the numerical bounds, enumerate the admissible vectors and perform the exhaustive graph search is available at:
\begin{center}

\url{https://github.com/LeBronzeAge/additive-cube-avoidance}.
\end{center}

\newpage

\section{Conclusion}

By applying a non-uniform morphism to the infinite word of Cassaigne et al., we have constructed an infinite additive-cube-free word over $\{0,1,3\}$. Together with Jamet's result, this completes the classification of three-element integer alphabets admitting additive-cube-free infinite words up to a single remaining case. In particular, any three-element integer alphabet over which additive cubes are unavoidable must form an arithmetic progression.

The natural remaining question is whether there exists an infinite additive-cube-free word over $\{0,1,2\}$. Given the success of this approach, it would be interesting to determine whether such a word can also be obtained as a morphic image of the same source word $\bm{w}$. Our initial attempts to find such a morphism have been unsuccessful, but the possibility remains open.

\section*{Statement of AI Use}
OpenAI's GPT-6.3 Astra was used throughout the development of this paper. In particular, it discovered the morphism $\tau$ given in Equation~\eqref{eq:tau}, assisted in developing the mathematical arguments, drafted portions of the manuscript and implemented the computational searches and verification procedures.

\printbibliography
\newpage
\appendix

\section{Background on Combinatorics on Words}\label{app:background}

We briefly recall some standard definitions from combinatorics on words. For a more comprehensive treatment, we refer the reader to Lothaire \cite{lothaire1}.

\subsection{Words and Factors}

An \emph{alphabet} $A$ is a finite non-empty set whose elements are called \emph{letters}. A \emph{finite word} over $A$ is a finite sequence $\bm{w}=w_0w_1\cdots w_{n-1}$ of letters in $A$, and a \emph{right-infinite word} is an infinite sequence $\bm{w}=w_0w_1w_2\cdots$. We denote the sets of finite and right-infinite words over $A$ by $A^*$ and $A^\omega$, respectively.

The \emph{length} of a finite word $\bm{w}$ is denoted by $|\bm{w}|$, and the number of occurrences of a letter $a\in A$ in $\bm{w}$ by $|\bm{w}|_a$. The unique word of length zero is called the \emph{empty word}, denoted by $\bm{\epsilon}$.

The \emph{concatenation} of two finite words $\bm{u}=u_0\cdots u_{n-1}$ and $\bm{v}=v_0\cdots v_{m-1}$ is the word
$$\bm{u}\bm{v}=u_0\cdots u_{n-1}v_0\cdots v_{m-1}.$$
Concatenation extends naturally to a finite word followed by a right-infinite word.

A finite word $\bm{v}$ is a \emph{factor} or \emph{block} of a word $\bm{w}$ if $\bm{w}=\bm{u}\bm{v}\bm{u}'$ for some words $\bm{u},\bm{u}'$. If $\bm{u}=\bm{\epsilon}$, then $\bm{v}$ is a \emph{prefix} of $\bm{w}$. Similarly, if $\bm{u}'=\bm{\epsilon}$, then $\bm{v}$ is a \emph{suffix} of $\bm{w}$. A prefix is \emph{proper} if it is strictly shorter than the word itself.

For example, the word $ababa$ contains two occurrences of the factor $aba$, starting at positions $0$ and $2$.

\subsection{Powers and Repetition Avoidance}

Let $k\geq2$ be an integer and let $\bm{w}=\bm{x}_1\bm{x}_2\cdots\bm{x}_k$, where the $\bm{x}_i$ are non-empty blocks of equal length. Following \cite{lothaire1,3blocks}, we distinguish three types of powers.

\begin{itemize}
    \item An \emph{ordinary $k$th power} if all the blocks are identical.
    \item An \emph{abelian $k$th power} if each block is a rearrangement of the letters of the first block.
    \item An \emph{additive $k$th power}, for $A\subseteq\mathbb{Z}$, if all the blocks have equal sum.
\end{itemize}

Second and third powers are called \emph{squares} and \emph{cubes}, respectively. Over an integer alphabet, we have
$$\text{ordinary $k$th power}\implies\text{abelian $k$th power}\implies\text{additive $k$th power}.$$

For example, $(012)(012)$ is an ordinary square, $(012)(210)$ is an abelian square but not an ordinary square, and $(03)(12)$ is an additive square but not an abelian square.

A word \emph{avoids} a given type of power if none of its factors is such a power. We say that a given type of power is \emph{avoidable} over $A$ if there exists a right-infinite word over $A$ avoiding it.

\subsection{Morphisms and Fixed Points}

Let $A$ and $B$ be finite alphabets. A \emph{morphism} is a map $h:A^*\to B^*$ satisfying
$$h(\bm{u}\bm{v})=h(\bm{u})h(\bm{v}),\qquad h(\bm{\epsilon})=\bm{\epsilon}.$$
Thus a morphism is completely determined by its action on individual letters. We call $h(a)$ the \emph{image} of $a$ or an \emph{$h$-block}. If $h(a)\neq\bm{\epsilon}$ for every $a\in A$, then $h$ extends naturally to right-infinite words by
$$h(w_0w_1w_2\cdots)=h(w_0)h(w_1)h(w_2)\cdots.$$

A morphism $\varphi:A^*\to A^*$ is called a \emph{substitution}. A word $\bm{w}$ is a \emph{fixed point} of $\varphi$ if $\varphi(\bm{w})=\bm{w}$.

Suppose that $\varphi$ maps every letter to a non-empty word and that $\varphi(a)=a\bm{u}$ for some $a\in A$ and non-empty word $\bm{u}$. Then
$$\varphi^{n+1}(a)=\varphi^n(a)\varphi^n(\bm{u}),$$
so each iterate is a proper prefix of the next. Consequently, the iterates determine a unique right-infinite word
$$\varphi^\infty(a)=\lim_{n\to\infty}\varphi^n(a),$$
which is a fixed point of $\varphi$.
\end{document}